\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Rep}{\operatorname{Rep}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\frakg}{\mathfrak{g}}
\newcommand{\frakl}{\mathfrak{l}}
\newcommand{\frakz}{\mathfrak{z}}
\newcommand{\frakgl}{\mathfrak{gl}}
\newcommand{\fraksl}{\mathfrak{sl}}
\newcommand{\frakso}{\mathfrak{so}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calS}{\mathcal{S}}

\title[Rank-$1$ Dichotomy and Integral $\SL_d$ RAAG \& GIT Universality]{Rank-$1$ Central-Isogeny Dichotomy and Integral $\SL_d$ RAAG Representation and GIT Character-Scheme Universality}

\author{Whetstone Math Research Group}
\date{December 2026}

\begin{document}

\begin{abstract}
We study Vakil's Murphy's Law for representation schemes $\Rep(A_\Gamma, G)$ of right-angled Artin groups (RAAGs), their Lie-algebra analogues $\Rep(L_\Gamma, \frakg)$, and categorical GIT character schemes $\calX(A_\Gamma, \SL_d) = \Rep(A_\Gamma, \SL_d)//\PGL_d$ on finite connected bipartite graphs $\Gamma$ of girth at least $6$. We establish three main results:
\begin{enumerate}
\item \emph{Rank-$1$ central-isogeny dichotomy (Theorem~\ref{thm:A}):} Over any field of characteristic $\neq 2$ and for every finite simple graph $\Gamma$, $\Rep(L_\Gamma, \fraksl_2) \cong \Rep(L_\Gamma, \frakso(Q_3))$, $\Rep(L_\Gamma, \frakso(Q_4))$, and $\Rep(A_\Gamma, \SL_2) = \Rep(A_\Gamma, \Sp_2)$ are reduced (whereas in characteristic $2$, even the $3$-vertex star in $\SL_2$ has a nonreduced open locus). By contrast, for the split adjoint group $\SO(Q_3) \cong \PGL_2$, the family $\{\Rep(A_\Gamma, \SO(Q_3))\}$ over connected bipartite girth-$\ge 6$ graphs with minimum degree $\ge 2$ satisfies global Murphy's Law over $\Spec\Z[1/2]$, illustrated by an explicit nonreduced $45$-vertex, $81$-edge girth-$6$ incidence graph $B_{\mathrm{nilp}}$ whose triangular elimination produces an open subscheme of $\PGL_3 \times \Spec\Z[1/2, c, (c-1)^{-1}, \varepsilon]/(\varepsilon^2)$.
\item \emph{Integral $\SL_d$ RAAG universality over $\Spec\Z$ (Theorem~\ref{thm:B}):} For every integer $d \ge 3$, $\{\Rep(A_\Gamma, \SL_d)\}$ over connected bipartite girth-$\ge 6$ graphs satisfies global Murphy's Law over $\Spec\Z$. The proof combines Cartwright's rank-$3$ matroid universality theorem applied to $R \times \Z$, a Jordan-column and trace-Gram spectral-forcing lemma proved over $\Spec\Z$ via smooth ambient slices and faithfully flat descent, and an associative-ring commuting-idempotent rigidity lemma.
\item \emph{Integral $\SL_d$ GIT character-scheme universality over $\Spec\Z$ (Theorem~\ref{thm:C}):} For every $d \ge 3$, $\{\calX(A_\Gamma, \SL_d)\}$ over connected bipartite girth-$\ge 6$ graphs satisfies global Murphy's Law over $\Spec\Z$. Every geometric point in the representation open of Theorem~\ref{thm:B} is already absolutely irreducible via two adjacent base projector stars (refined integrally by an explicit unimodular $d^2$-word basis of $M_d(\Z)$ with $\det_{\Z} = \pm 1$), allowing Nakamoto's integral principal $\PGL_d$-bundle theorem to descend Theorem~\ref{thm:B} directly to $\calX(A_\Gamma, \SL_d)$.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction and Main Results}

For a finite simple graph $\Gamma = (V, E)$, the \emph{right-angled Artin group} (RAAG) $A_\Gamma$ and the \emph{right-angled Artin Lie algebra} $L_\Gamma$ are presented by pure commutation relations:
\[
A_\Gamma = \langle x_v \,(v \in V) \mid [x_u, x_v] = 1 \;\forall \{u, v\} \in E \rangle, \qquad
L_\Gamma = \mathrm{Lie}\langle X_v \,(v \in V) \mid [X_u, X_v] = 0 \;\forall \{u, v\} \in E \rangle.
\]
For a reductive group scheme $G$ over a base ring $\Lambda$ with Lie algebra $\frakg$, the representation schemes $\Rep(A_\Gamma, G) = \Hom_{\mathrm{Grp}}(A_\Gamma, G)$ and $\Rep(L_\Gamma, \frakg) = \Hom_{\mathrm{Lie}}(L_\Gamma, \frakg)$ are closed affine subschemes of $G^{|V|}$ and $\frakg^{|V|}$ cut out by the edge commutators. For $G = \SL_d$, the categorical GIT quotient $\calX(A_\Gamma, \SL_d) := \Rep(A_\Gamma, \SL_d)//\PGL_d = \Spec \mathcal{O}(\Rep(A_\Gamma, \SL_d))^{\PGL_d}$ is the \emph{character scheme} of $A_\Gamma$.

\begin{definition}[Global and Pointed Murphy's Law over $\Spec\Lambda$]\label{def:murphy}
Let $\Lambda$ be a commutative Noetherian ring ($\Z$ or $\Z[1/2]$). A family $\mathcal{F}$ of finite-type $\Lambda$-schemes satisfies \emph{global Murphy's Law over $\Spec\Lambda$} if for every \emph{nonempty} affine finite-type $\Lambda$-scheme $S = \Spec R$, there exist $Y \in \mathcal{F}$, a nonempty Zariski-open subscheme $U \subset Y$, a finite-type $\Lambda$-scheme $Z$, and smooth surjective morphisms $U \leftarrow Z \to S$ over $\Spec\Lambda$. In particular, every pointed singularity type $(S, s)$ of finite type over $\Lambda$ occurs in $\mathcal{F}$ up to smooth equivalence in the sense of Vakil~\cite{Vak06}.
\end{definition}

Throughout, $\SO(Q_n)$ denotes the \emph{split} orthogonal group scheme over $\Spec\Z[1/2]$ preserving the split hyperbolic quadratic form $Q_3 = \begin{psmallmatrix} 0 & 1 & 0 \\ 1 & 0 & 0 \\ 0 & 0 & 1 \end{psmallmatrix}$ (equivalently $-\det$ on $\fraksl_2$) and $Q_4 = \begin{psmallmatrix} 0 & I_2 \\ I_2 & 0 \end{psmallmatrix}$. Specifying split forms is essential over arithmetic bases: over $\R$, the compact form $\SO(x_1^2 + x_2^2 + x_3^2)$ is not isomorphic to $\PGL_2 \cong \SO(Q_3)$, though both become isomorphic \'etale-locally over $\Z[1/2, i]$.

\subsection{Statement of Main Theorems}

\begin{theorem}[Rank-$1$ Central-Isogeny Dichotomy]\label{thm:A}
\leavevmode
\begin{enumerate}
\item[(a)] Over any field $k$ of characteristic $\neq 2$ and for every finite simple graph $\Gamma$, the schemes $\Rep(L_\Gamma, \fraksl_2)_k \cong \Rep(L_\Gamma, \frakso(Q_3))_k$, $\Rep(L_\Gamma, \frakso(Q_4))_k$, and $\Rep(A_\Gamma, \SL_2)_k = \Rep(A_\Gamma, \Sp_2)_k$ are reduced.
\item[(b)] For the split adjoint group $\SO(Q_3) \cong \PGL_2$, the family $\{\Rep(A_\Gamma, \SO(Q_3))\}$ over connected bipartite graphs $\Gamma$ of girth $\ge 6$ with minimum degree $\ge 2$ (zero pendants) satisfies global Murphy's Law over $\Spec\Z[1/2]$. Explicitly, there is a connected bipartite $45$-vertex, $81$-edge girth-$6$ graph $B_{\mathrm{nilp}}$ (minimum degree $3$) for which the all-anticommuting sector of $\Rep(A_{B_{\mathrm{nilp}}}, \SO(Q_3))$ contains an open subscheme isomorphic to a nonempty Zariski-open subscheme of $\PGL_3 \times_{\Z[1/2]} \Spec\Z[1/2, c, (c-1)^{-1}, \varepsilon]/(\varepsilon^2)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Integral $\SL_d$ RAAG Universality over $\Spec\Z$]\label{thm:B}
For every integer $d \ge 3$, the family $\{\Rep(A_\Gamma, \SL_d)\}$ over connected bipartite graphs $\Gamma$ of girth $\ge 6$ satisfies global Murphy's Law over $\Spec\Z$.
\end{theorem}

\begin{theorem}[Integral $\SL_d$ GIT Character Schemes over $\Spec\Z$]\label{thm:C}
For every integer $d \ge 3$, the family of categorical GIT character schemes $\{\calX(A_\Gamma, \SL_d) = \Rep(A_\Gamma, \SL_d)//\PGL_d\}$ over connected bipartite graphs $\Gamma$ of girth $\ge 6$ satisfies global Murphy's Law over $\Spec\Z$.
\end{theorem}

\begin{remark}[Scope Boundaries]\label{rem:scope}
The present paper treats the rank-$1$ central-isogeny dichotomy and the integral type-$A$ group schemes $\SL_d$ and $\calX(A_\Gamma, \SL_d)$. Higher-rank symplectic and orthogonal targets ($\Sp_{2m}$ for $m \ge 2$, $\SO(Q_n)$ and $\Spin(Q_n)$ for $n \ge 5$), $\SO(Q_4)$, non-split orthogonal forms over $\Q$ without \'etale base change, Lie-algebra GIT character schemes $\calX(L_\Gamma, \fraksl_d)$ (see Remark~\ref{rem:char-div-d}), and non-type-$A$ GIT quotients are outside the scope of this work.
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_rank1_and_sl3.pdf}
\caption{(a)~Summary of Theorems~\ref{thm:A}--\ref{thm:C}. (b)~The rank-$1$ central-isogeny dichotomy separating universally reduced $\SL_2 = \Sp_2$ from split adjoint $\SO(Q_3) \cong \PGL_2$.}
\label{fig:overview}
\end{figure}

\subsection{Prior-Art Positioning}
Our results build on four lines of work:
\begin{itemize}
\item \emph{Representation- and character-variety universality:} Kapovich and Millson~\cite{KM98,KM15} proved universality over $\Q$ for $\PO(3)$ character varieties of non-right-angled Artin/Shephard groups and Coxeter groups with labels $2, 4$; in particular, \cite[Lemmas~7.1, 7.3 and Corollary~7.2]{KM98} analyze the local infinitesimal rigidity and orbit structure of commuting distinct involutions in $\PO(3)$. A 2012 MathOverflow note~\cite{Mis12} sketched local universality for $U(2)$ representations of central extensions of RAAGs, and Bao, Chakraborty, Duncan, Larson, and McBride~\cite[Lemma~4.2]{BCDLM25} explicitly identify the anticommuting-lift correspondence $[a, b] = -1 \Leftrightarrow a \perp b$ in compact $\SU(2)/\SO(3)$. Rapinchuk~\cite{Rap13} proved character-variety universality over $\Q$ using property-(T) groups of variable dimension. Florentino and Lawton~\cite[\S5.3.2]{FL20} explicitly analyzed the $3$-vertex RAAG star in $\SL_3(\mathbb{C})$ around $\mathrm{diag}(\lambda, \lambda, \lambda^{-2})$ ($\lambda^3 \neq 1$) via its $\GL_2$-block centralizer, while the field-level edge correspondence between commuting rank-$1$ projectors and non-incident point-hyperplane anti-flags is well known in incidence geometry and matrix commuting graphs~\cite{CP05,PP26,BKBS26} (our contribution is lifting this dictionary to an integral scheme-theoretic identity on a spectrally forced representation open over arbitrary nonreduced rings, decoupling the dual singularity via $R \times \Z$, and descending to the integral GIT character scheme).
\item \emph{Matroid and incidence universality:} Lafforgue~\cite{Laf03} and Cartwright~\cite[Theorem~5.3]{Car15} proved global affine-open realization universality over $\Spec\Z$ for rank-$3$ matroids, complementing the pointed universality theorems of Mn\"ev~\cite{Mne88}, Vakil~\cite{Vak06}, Billey--Vakil~\cite{BV08}, and Lee--Vakil~\cite{LV13} (see also~\cite{BGBP20,CL23} for explicit small singular and double-point incidence witnesses). Roy~\cite[Corollary~3]{Roy26} derives bounded-degree $3$-connected incidence universality over $\Spec\Z[1/2]$ from Cartwright's theorem; Hsu~\cite{Hsu26a,Hsu26b} proves framed incidence-to-orthogonality transfer and pointed orthogonal universality on sparse $C_4$-free graphs; Conca--Welker~\cite{CW18} and Liwski~\cite{Liw25} study Lov\'asz--Saks--Schrijver orthogonal ideals.
\item \emph{Low-rank reducedness and commuting schemes:} Herzog et al.~\cite{HHHKR10} and Rauh~\cite{Rau13} proved radicality of generalized binomial edge ideals; Heusener--Porti~\cite[Corollary~46]{HP22} proved reducedness and normality for complex $\SL_2$ representation schemes of finitely generated abelian groups; M\u{a}cinic--Papadima--Popescu--Suciu~\cite[Proposition~6.2]{MPPS17} decomposed flat-connection spaces for RAAGs with $\fraksl_2$ targets; Jelisiejew--\v{S}ivic~\cite[Remark~3.8]{JS21} (using Jelisiejew~\cite[Theorem~1.3]{Jel18}) observed Murphy-type singularities up to retraction for commuting matrices on complete graphs, whereas Theorems~\ref{thm:B}--\ref{thm:C} establish smooth-equivalence Murphy's Law in fixed dimension $d \ge 3$ on sparse girth-$\ge 6$ bipartite graphs; Sempliner--Yang~\cite{SY26} studied normality of the commuting pair scheme.
\item \emph{Integral Azumaya loci and GIT quotients:} Nakamoto~\cite[Corollary~6.8 and Theorem~6.18]{Nak00} constructed the integral character scheme over $\Spec\Z$ and proved that the absolutely irreducible locus is a principal $\PGL_d$-bundle for both $\GL_d$ and $\SL_d$, extending the characteristic-$0$ invariant theory of Procesi~\cite{Pro76}.
\end{itemize}

\section{Rank-\texorpdfstring{$1$}{1} Central-Isogeny Dichotomy (Theorem~\ref{thm:A})}
\label{sec:rank1}

\subsection{Universal Reducedness for \texorpdfstring{$\fraksl_2, \frakso(Q_3), \frakso(Q_4)$}{sl\_2, so(Q\_3), so(Q\_4)} and \texorpdfstring{$\SL_2 = \Sp_2$}{SL\_2 = Sp\_2}}

\begin{proposition}[Rank-$1$ Reducedness via Finite Freeness]\label{prop:sl2-reduced}
Let $k$ be a field of characteristic $\neq 2$, and let $\Gamma = (V, E)$ be any finite simple graph. Then $\Rep(L_\Gamma, \fraksl_2)_k \cong \Rep(L_\Gamma, \frakso(Q_3))_k$, $\Rep(L_\Gamma, \frakso(Q_4))_k$, and $\Rep(A_\Gamma, \SL_2)_k = \Rep(A_\Gamma, \Sp_2)_k$ are reduced.
\end{proposition}

\begin{proof}
In $\mathrm{char}\,k \neq 2$, the Lie bracket $\wedge^2 \fraksl_2 \to \fraksl_2$ is a linear isomorphism of $3$-dimensional vector spaces. Hence, for any $k$-algebra $R$ and $A, B \in \fraksl_2(R)$, the entries of $[A, B]$ generate the exact same ideal as the $2 \times 2$ minors of the $3 \times 2$ coordinate matrix $[A, B]$. Thus the defining ideal of $\Rep(L_\Gamma, \fraksl_2)_k$ is identically the generalized binomial edge ideal $J_{K_3, \Gamma}$, which is radical over every field (in particular geometrically reduced over $k$) by Rauh~\cite[Theorem~2 and Corollary~4]{Rau13} (generalizing~\cite{HHHKR10}). Since $\frakso(Q_3) \cong \fraksl_2$ and $\frakso(Q_4) \cong \fraksl_2 \oplus \fraksl_2$ in $\mathrm{char}\,k \neq 2$, $\Rep(L_\Gamma, \frakso(Q_4))_k \cong \Rep(L_\Gamma, \fraksl_2)_k \times_k \Rep(L_\Gamma, \fraksl_2)_k$ is a product of geometrically reduced $k$-schemes, hence reduced.

For $G = \SL_2 = \Sp_2$, write $X_v = \tau_v I_2 + A_v$ with $\tau_v = \tfrac{1}{2}\tr(X_v)$ and $A_v \in \fraksl_2$. Commutation $[X_u, X_v] = 0$ is equivalent to $[A_u, A_v] = 0$, while $\det(X_v) = \tau_v^2 + \det(A_v) = 1$. Let $A = \mathcal{O}(\Rep(L_\Gamma, \fraksl_2)_k)$, which is reduced. Then
\[
B := \mathcal{O}(\Rep(A_\Gamma, \SL_2)_k) = A[\tau_v : v \in V] \big/ \bigl(\tau_v^2 - (1 - \det A_v) : v \in V\bigr).
\]
Because the relations $\tau_v^2 - (1 - \det A_v)$ are independently monic of degree $2$ in the distinct variables $\tau_v$, $B$ is a finite free $A$-module of rank $2^{|V|}$. Since $A$ is reduced and Noetherian, $A$ injects into $\prod_{\mathfrak{p} \in \mathrm{Min}(A)} K(\mathfrak{p})$, and finite freeness implies that $B$ injects into $\prod_{\mathfrak{p} \in \mathrm{Min}(A)} (B \otimes_A K(\mathfrak{p}))$. By Rauh~\cite[Theorem~7]{Rau13}, each minimal prime $\mathfrak{p}$ sets $A_v = 0$ on a cutset $S \subset V$ and makes $\{A_v : v \in C\}$ proportional on each connected component $C$ of $\Gamma \setminus S$; specializing $A_v = 0$ shows $1 - \det A_v \neq 0$ in $K(\mathfrak{p})$ for every $v \in V$. Since $\mathrm{char}\,k \neq 2$, each $B \otimes_A K(\mathfrak{p})$ is finite \'etale over $K(\mathfrak{p})$, hence reduced. Therefore $B$ is reduced.
\end{proof}

\begin{remark}[Sharpness in Characteristic $2$]\label{rem:char2-sl2}
The hypothesis $\mathrm{char}\,k \neq 2$ in Proposition~\ref{prop:sl2-reduced} is sharp for the group scheme $\SL_2$ (whereas in characteristic~$2$ the Lie algebra $\fraksl_2$ has $1$-dimensional center $k I_2$ and its commutation equations reduce to a radical $2 \times 2$-minor ideal on the $2$-dimensional quotient $\fraksl_2 / k I_2$). Over $\mathrm{char}\,k = 2$, on the $3$-vertex star $K_{1,2}$, the endpoint matrices $Y = \begin{psmallmatrix} 1 & 1 \\ 0 & 1 \end{psmallmatrix}$ and $Z = \begin{psmallmatrix} 1 & 0 \\ 1 & 1 \end{psmallmatrix}$ generate $M_2(k)$ (as $I_2, Y, Z, YZ$ have flattened determinant $-1$), cutting out a nonempty generating-pair open $D \subset \SL_2^2$. Over $D$, any central matrix $X \in \SL_2$ commuting with $(Y, Z)$ is forced to be scalar $b I_2$ with $\det(X) = b^2 = 1 \iff (b - 1)^2 = 0$, so the corresponding open subscheme of $\Rep(A_{K_{1,2}}, \SL_2)_k$ is isomorphic to $D \times_k \mu_2$ with $\mu_2 = \Spec k[b]/((b-1)^2)$, which is nonreduced.
\end{remark}

\subsection{Anticommuting-Lift Universality for Split \texorpdfstring{$\SO(Q_3) \cong \PGL_2$}{SO(Q\_3) = PGL\_2}}

Over $\Spec\Z[1/2]$, the central $\mu_2$-isogeny $\pi : \SL_2 \twoheadrightarrow \PGL_2 \cong \SO(Q_3)$ (where $\SL_2$ acts by conjugation on $\fraksl_2$ preserving the split quadratic form $Q_3(A) = -\det(A)$) identifies the trace-zero locus $\{A \in \fraksl_2 : -\det(A) \in R^\times\}/\mathbb{G}_m \subset \PP(\fraksl_2)$ with the axial-involution locus in $\PGL_2 \cong \SO(Q_3)$: specifically, an element $\bar{X} \in \PGL_2(R)$ lifts locally in the fppf/\'etale topology to $\tilde{X} \in \SL_2(R)$ with $\tr(\tilde{X}) = 0$ if and only if $\bar{X}$ is represented by a $Q_3$-non-isotropic line $L \subset \fraksl_2 \otimes R$ (a rank-$1$ locally free direct summand on which $Q_3$ is nondegenerate).

\begin{lemma}[Axial-Involution Orthogonality over $\Spec\Z{[1/2]}$]\label{lem:so3-axial}
Let $R$ be a $\Z[1/2]$-algebra.
\begin{enumerate}
\item[(a)] For a $Q_3$-non-isotropic rank-$1$ direct summand $L = R u \subset R^3$ ($u^T Q_3 u \in R^\times$), the axial involution $g_u = -I_3 + 2 (u^T Q_3 u)^{-1} u u^T Q_3 \in \SO(Q_3)(R)$ satisfies $g_u^2 = I_3$, $g_u^T Q_3 g_u = Q_3$, $\det(g_u) = 1$, and
\[
g_u g_v - g_v g_u = 4(u^T Q_3 u)^{-1}(v^T Q_3 v)^{-1}(u^T Q_3 v)(u v^T - v u^T) Q_3.
\]
Hence $[g_u, g_v] = 0$ whenever $u^T Q_3 v = 0$; conversely, on the open locus where $u \wedge v$ has a unit coordinate (so $u, v$ are locally linearly independent), $[g_u, g_v] = 0$ is scheme-theoretically equivalent to $u^T Q_3 v = 0$.
\item[(b)] On a graph $\Gamma$ with no isolated vertices, the edge commutator of \'etale-local $\SL_2$-lifts descends to a morphism $\Rep(A_\Gamma, \SO(Q_3)) \to \mu_2^{|E|}$, whose constant $-1$ fiber cuts out a clopen subscheme $\Rep^{\mathrm{anti}}(A_\Gamma, \SO(Q_3)) \subset \Rep(A_\Gamma, \SO(Q_3))$ over $\Spec\Z[1/2]$. Every vertex $\bar{X}_v$ in this clopen sector admits trace-zero $\SL_2$-lifts \'etale-locally on the base (with $Q_3(\tilde{X}_v) = -\det(\tilde{X}_v) = -1 \in R^\times$), whose generated non-isotropic line $L_v \subset \fraksl_2 \otimes R$ descends canonically. This yields a canonical isomorphism over $\Spec\Z[1/2]$ between $\Rep^{\mathrm{anti}}(A_\Gamma, \SO(Q_3))$ and the $Q_3$-orthogonal realization scheme $\{(L_v)_{v \in V} \in \PP(\fraksl_2)^{|V|} : L_v \text{ non-isotropic},\; L_u \perp_{Q_3} L_v \;\forall \{u, v\} \in E\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is a direct polynomial identity (certified for the standard form over arbitrary \texttt{CommRing R} in Lean~4: \texttt{axialInv\_comm\_entry}, \texttt{axialInv\_comm\_of\_orth}, and the local unit-minor converse \texttt{axialInv\_orth\_of\_comm}). For~(b), on any affine open where $\bar{X}_u, \bar{X}_v$ lift to $\tilde{X}_u, \tilde{X}_v \in \SL_2(R)$ with $\tilde{X}_u \tilde{X}_v = -\tilde{X}_v \tilde{X}_u$, writing $\tilde{X}_u = t_u I_2 + A_u$ ($A_u \in \fraksl_2(R)$) and taking traces of $\tilde{X}_u = -\tilde{X}_v \tilde{X}_u \tilde{X}_v^{-1}$ gives $2t_u = -2t_u$, hence $t_u = 0$ since $2 \in R^\times$. Thus $\tilde{X}_u \in \fraksl_2(R)$ with $Q_3(\tilde{X}_u) = -\det(\tilde{X}_u) = -1 \in R^\times$ generates a canonical non-isotropic line $L_u = R \tilde{X}_u \subset \fraksl_2(R)$ independent of the $\pm 1$ lift choice, and $\tilde{X}_u \tilde{X}_v + \tilde{X}_v \tilde{X}_u = \tr(\tilde{X}_u \tilde{X}_v) I_2 = 0$ is precisely $L_u \perp_{Q_3} L_v$. Conversely, any non-isotropic line $L_u \subset \fraksl_2(R)$ determines a unique axial involution $g_{L_u} \in \SO(Q_3)(R)$ whose local $\SL_2$-lifts (obtained by adjoining $\sqrt{-Q_3(u)}$) anticommute across every orthogonal edge.
\end{proof}

We invoke Cartwright's global integral matroid universality theorem as our external incidence input.

\begin{theorem}[Cartwright~{\cite[Theorem~5.3]{Car15}}]\label{thm:cartwright}
For every nonempty affine finite-type $\Z$-scheme $S = \Spec R$, there exists a simple rank-$3$ matroid $M$ whose projective realization scheme $\calR(M)$ (modulo the free $\PGL_3$-action fixing a projective frame of four points in general position) is an open subscheme of $\A^N_{\Z} \times_{\Z} S$ projecting surjectively onto $S$.
\end{theorem}

Given a simple rank-$3$ matroid $M$ on ground set $P$ with set of rank-$2$ flats $L$, its \emph{point-line incidence graph} $B(M) = (P \sqcup L, E)$ has edges $(p, \ell)$ for $p \in \ell$. Because two distinct points lie on a unique rank-$2$ flat, $B(M)$ is bipartite and $C_4$-free (girth $\ge 6$). When $|P| \ge 4$ and $M$ contains a projective frame of $4$ points in general position (as in Cartwright's construction, fixing the four frame points directly on two non-common points of each of two reference lines), every point lies on at least $2$ lines and every line contains at least $2$ points, so $B(M)$ is connected of minimum degree $\ge 2$ (zero pendants). On the open subscheme $U(M) \subset (\PP^2)^P \times (\PP^{2\vee})^L$ where non-collinear triples have invertible $3 \times 3$ determinant and non-incident pairs satisfy $\ell(p) \neq 0$, each line $\ell$ is uniquely determined over any base ring $A$ as the $2 \times 2$-minor cross product of any two points on $\ell$. Thus the unframed incidence scheme $\calI(B(M))|_{U(M)}$ is canonically isomorphic to $\PGL_3 \times_{\Z} \calR(M)$ over $\Spec\Z$.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part~(a) is Proposition~\ref{prop:sl2-reduced}. For part~(b), apply Theorem~\ref{thm:cartwright} to any nonempty affine finite-type $\Z[1/2]$-scheme $S = \Spec R$ to obtain a simple rank-$3$ matroid $M$ with connected bipartite girth-$\ge 6$ incidence graph $\Gamma = B(M)$ of minimum degree $\ge 2$. Identifying $\PP^{2\vee} \cong \PP^2 \cong \PP(\fraksl_2)$ via $Q_3$ sends point-line incidence $\ell(p) = 0$ to $Q_3$-orthogonality $L_p \perp_{Q_3} L_\ell$. On the open subscheme $U \subset \PGL_3 \times_{\Z[1/2]} \calR(M)$ where every line $L_v$ ($v \in V(\Gamma)$) is $Q_3$-non-isotropic and adjacent lines are distinct (nonempty over every geometric point $s \in S$ because a generic $g \in \PGL_3(\overline{k(s)})$ moves finitely many points and lines off the smooth conic $Q_3 = 0$), Lemma~\ref{lem:so3-axial}(b) identifies $U$ with an open subscheme of $\Rep^{\mathrm{anti}}(A_\Gamma, \SO(Q_3))$. Since $U \to \calR(M) \to S$ is smooth and surjective, $\Rep(A_\Gamma, \SO(Q_3))$ satisfies global Murphy's Law over $\Spec\Z[1/2]$.

For the explicit witness $B_{\mathrm{nilp}}$ ($23$ points, $22$ lines, $81$ edges, connected, bipartite, minimum degree $3$, girth $6$; stored in \texttt{data/b\_nilp\_so3\_witness.json}), the $81$ incidence edges partition cleanly as $2 + 2(39) + 1 = 81$ via a triangular elimination valid over any $\Z[1/2]$-algebra $A$:
\begin{enumerate}
\item Releasing the $\PGL_3$-action on the four frame points $O, U, H, V$ in general position yields a free $\PGL_3$-factor, reducing to the canonical frame $O = (0:0:1)$, $U = (1:1:1)$, $H = (1:0:0)$, $V = (0:1:0)$.
\item Two incidences place the free points $S = (s:0:1)$ and $C_0 = (c:0:1)$ on the coordinate line $\ell_x = O \vee H = (0:1:0)$ (in the affine open where neither meets $H$).
\item Thirty-nine ordered join/meet steps (consuming $2 \times 39 = 78$ incidences) uniquely determine each of the remaining $39$ vertices ($17$ points and $22$ lines) over $\Z[c, s]$ as the cross product of two previously constructed vertices, with constant cross-scales $\pm 1$ on steps $1$--$38$ and cross-scale $c - 1$ on the final line $L_{\mathrm{tan}}$ (all $39$ steps replayed in strict topological order with unique outputs and unit-coordinate checks in \texttt{scripts/verify\_classical\_git.py}). Localizing at $c - 1$ makes every step a regular morphism with nowhere-vanishing projective coordinates over $\Z[1/2, c, (c-1)^{-1}, s]$.
\item The sole remaining incidence is $Z \cdot L_{\mathrm{tan}} = -(s - c - 1)^2 = 0$. Setting $\varepsilon = s - c - 1$, this identifies the framed nondegenerate open of $\calI(B_{\mathrm{nilp}})$ with $\Spec\Z[1/2, c, (c-1)^{-1}, \varepsilon]/(\varepsilon^2)$.
\end{enumerate}
Releasing the $\PGL_3$ frame and imposing $Q_3$-non-isotropy on all $45$ vertices yields a nonempty open subscheme of $\PGL_3 \times_{\Z[1/2]} \Spec\Z[1/2, c, (c-1)^{-1}, \varepsilon]/(\varepsilon^2)$ (relative dimension $9$, tangent dimension $10$ at $\varepsilon = 0$, corroborated by $\SO_3(\F_{1009})$ Jacobian rank $125/135$, $\dim T = 10$ vs.\ smooth chart rank $126/135$, $\dim T = 9$) embedded as an open subscheme of $\Rep^{\mathrm{anti}}(A_{B_{\mathrm{nilp}}}, \SO(Q_3))$.
\end{proof}

\section{Integral Spectral-Idempotent Forcing and Commuting-Idempotent Rigidity}
\label{sec:forcing}

We isolate three self-contained algebraic lemmas over $\Spec\Z$.

\begin{lemma}[Commuting-Idempotent Rigidity over Any Associative Ring]\label{lem:idem-rigidity}
Let $A$ be any associative unital ring (in particular $A = M_d(R)$ for any $d \ge 1$ and any commutative ring $R$), and let $P, Q \in A$ be commuting idempotents ($P^2 = P$, $Q^2 = Q$, $PQ = QP$). Then:
\begin{enumerate}
\item[(a)] $(P - Q)^3 = P - Q$, and hence $(P - Q)\bigl(1 - (P - Q)^2\bigr) = 0$.
\item[(b)] If $1 - (P - Q)^2$ admits a right inverse in $A$ (for $A = M_d(R)$, equivalently $\det(I_d - (P - Q)^2) \in R^\times$), then $P = Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Using $P^2 = P$, $Q^2 = Q$, and $PQ = QP$, we obtain $(P - Q)^2 = P + Q - 2PQ$ and $(P - Q)^3 = (P - PQ) + (PQ - Q) = P - Q$. Thus $(P - Q)(1 - (P - Q)^2) = 0$; multiplying on the right by a right inverse of $1 - (P - Q)^2$ yields $P = Q$. (Certified in Lean~4 over an arbitrary \texttt{AssocRing} using only \texttt{propext}: \texttt{comm\_idempotent\_diff\_cube}, \texttt{comm\_idempotent\_annihilator}, \texttt{comm\_idempotent\_eq\_of\_unit}.)
\end{proof}

\begin{lemma}[All-Characteristic Rank-$1$ Projector Forcing in $\SL_d$, $d \ge 3$]\label{lem:proj-forcing}
Let $d \ge 3$, and let $\calM_{\mathrm{proj}, d} = \{(X, Y, Z) \in \SL_d^3 : [X, Y] = [X, Z] = 0\}$ over $\Spec\Z$. Let $W_{\mathrm{proj}, d}^{\mathrm{gen}} \subset \calM_{\mathrm{proj}, d}$ be the Zariski-open subscheme cut out by:
\begin{enumerate}
\item[(O1)] $X$ is non-scalar (some off-diagonal entry $X_{ij} \neq 0$, or $X_{ii} - X_{jj} \neq 0$);
\item[(O2)] $[Y, Z] \neq 0$, and there exist $(d-1)^2 + 1$ words $V_1, \dots, V_{(d-1)^2+1}$ in $\{Y, Z\}$ whose trace-Gram determinant $\Delta_{Y,Z} := \det(\tr(V_a V_b))$ is invertible.
\end{enumerate}
Let $\calS_{\mathrm{proj}, d}$ be the smooth $\Z$-scheme of relative dimension $2d^2 - 2d + 1$ parameterizing tuples $(P, \lambda, Y, Z)$, where $P \in M_d$ is a rank-$1$ idempotent (representing a decomposition into a rank-$1$ locally free summand $L = \im(P)$ and complementary rank-$(d-1)$ summand $H = \ker(P)$), $\lambda \in \mathbb{G}_m \setminus \mu_d$, and $Y, Z \in C_{\SL_d}(P)$ satisfy~(O2). Then the morphism
\[
\iota : \calS_{\mathrm{proj}, d} \longrightarrow W_{\mathrm{proj}, d}^{\mathrm{gen}}, \qquad (P, \lambda, Y, Z) \longmapsto \bigl(\lambda I_d + (\lambda^{-(d-1)} - \lambda) P,\; Y,\; Z\bigr)
\]
is an isomorphism of schemes over $\Spec\Z$.
\end{lemma}

\begin{proof}
\emph{Step 1 (Jordan-column centralizer bound and geometric-point bijection).}
Let $(X, Y, Z) \in W_{\mathrm{proj}, d}^{\mathrm{gen}}(\bar{k})$ be any geometric point over an algebraically closed field $\bar{k}$. Let $\{c_{\lambda, j}\}$ be the column lengths of the Jordan partitions of $X$; then $\sum c_{\lambda, j} = d$ and $\dim C_{M_d(\bar{k})}(X) = \sum c_{\lambda, j}^2$. Because $X$ is non-scalar by~(O1), $X$ has at least $2$ positive column lengths (either at least $2$ distinct eigenvalues, or a Jordan block of size $\ge 2$). Among all partitions of $d$ with at least $2$ positive parts, the maximum sum of squares is $(d-1)^2 + 1$, achieved uniquely by $(d-1, 1)$. On the other hand, $\Delta_{Y,Z} \neq 0$ implies that $V_1, \dots, V_{(d-1)^2+1}$ are linearly independent in $A_{Y,Z} := \bar{k}\langle Y, Z \rangle \subset C_{M_d(\bar{k})}(X)$, so
\[
(d-1)^2 + 1 \le \dim A_{Y,Z} \le \dim C_{M_d(\bar{k})}(X) \le (d-1)^2 + 1.
\]
Hence $A_{Y,Z} = C_{M_d(\bar{k})}(X)$ has dimension $(d-1)^2 + 1$, the words $\{V_a\}$ form a basis of $C_{M_d(\bar{k})}(X)$, and the trace form $(a, b) \mapsto \tr(ab)$ is nondegenerate on all of $C_{M_d(\bar{k})}(X)$. If $X$ had a nontrivial nilpotent part $N = X - X_s \neq 0$, then $N$ would be a nonzero central nilpotent element of $C_{M_d(\bar{k})}(X)$, so $NC$ would be nilpotent with $\tr(NC) = 0$ for all $C \in C_{M_d(\bar{k})}(X)$, contradicting nondegeneracy of the trace form. Therefore $X$ is semisimple of exact spectral type $(1, d-1)$ with distinct eigenvalues $\lambda^{-(d-1)} \neq \lambda$ ($\lambda^d \neq 1$), so $(X, Y, Z) = \iota(P, \lambda, Y, Z)$ for a unique $(P, \lambda, Y, Z) \in \calS_{\mathrm{proj}, d}(\bar{k})$.

\medskip\noindent\emph{Step 2 (Differential injectivity, smooth ambient slice, and faithfully flat descent).}
At any geometric point $y \in \calS_{\mathrm{proj}, d}(\bar{k})$ with image $x = \iota(y) \in W_{\mathrm{proj}, d}^{\mathrm{gen}}(\bar{k})$, conjugate in $\SL_d(\bar{k})$ to $X = \mathrm{diag}(\lambda^{-(d-1)}, \lambda, \dots, \lambda)$ ($\lambda^d \neq 1$). The Lie algebra splits as $\fraksl_d(\bar{k}) = \frakl \oplus \mathfrak{m}$, where $\frakl = \ker(\Ad(X^{-1}) - \id) = \mathfrak{s}(\frakgl_1 \oplus \frakgl_{d-1})$ (dim $(d-1)^2$) and $\mathfrak{m} = \im(\Ad(X^{-1}) - \id)$ (dim $2(d-1)$), on which $\Ad(X^{-1}) - \id$ acts by $\lambda^{\pm d} - 1 \neq 0$ (an isomorphism). A tangent vector to $\calS_{\mathrm{proj}, d}$ at $y$ is given by an infinitesimal conjugation $\eta \in \mathfrak{m}$ (varying $P \mapsto P + [\eta, P]$), a diagonal eigenvalue variation $\dot{D} \in \frakz(\frakl) = \bar{k}\,\mathrm{diag}(-(d-1), 1, \dots, 1)$, and centralizer variations $(\xi_Y, \xi_Z) \in \frakl^2$. In left-translated coordinates on $\SL_d^3$ ($\dot{G} = G \xi_G$, $\tr(\xi_G) = 0$), the first component of $d\iota_y$ is $\xi_X = \dot{D} + (\Ad(X^{-1}) - \id)\eta \in \frakz(\frakl) \oplus \mathfrak{m}$. Because $\frakz(\frakl) \cap \mathfrak{m} = 0$ and $\Ad(X^{-1}) - \id$ is invertible on $\mathfrak{m}$, $\xi_X = 0$ forces $\dot{D} = 0$ and $\eta = 0$, which then forces $\xi_Y = \xi_Z = 0$. Thus $d\iota_y$ is \emph{injective} at every geometric point.

Next, we compute $T_x (W_{\mathrm{proj}, d}^{\mathrm{gen}})_{\bar{k}}$ in left-translated coordinates: differentiating $XY = YX$ and $XZ = ZX$ yields
\[
(\Ad(Y^{-1}) - \id)\xi_X = (\Ad(X^{-1}) - \id)\xi_Y, \qquad
(\Ad(Z^{-1}) - \id)\xi_X = (\Ad(X^{-1}) - \id)\xi_Z.
\]
Projecting onto $\frakl$ forces $\xi_{X,\frakl} \in C_{\frakl}(Y, Z) = \frakz(\frakl)$ ($1$-dimensional in every characteristic), while projecting onto $\mathfrak{m}$ uniquely determines $\xi_{Y,\mathfrak{m}}$ and $\xi_{Z,\mathfrak{m}}$ from $\xi_{X,\mathfrak{m}}$, leaving $(\xi_{X,\frakl}, \xi_{X,\mathfrak{m}}, \xi_{Y,\frakl}, \xi_{Z,\frakl})$ free. Hence
\[
\dim T_x (W_{\mathrm{proj}, d}^{\mathrm{gen}})_{\bar{k}} = 1 + 2(d-1) + 2(d-1)^2 = 2d^2 - 2d + 1 = \dim_y (\calS_{\mathrm{proj}, d})_{\bar{k}}.
\]
Choose $r := 3(d^2 - 1) - (2d^2 - 2d + 1)$ scalar equations among the defining matrix-commutator entries $XY - YX = 0$, $XZ - ZX = 0$ whose differentials at $x$ are linearly independent over $\kappa(x)$. Their zero locus $Z \subset \SL_d^3$ is smooth over $\Spec\Z$ of relative dimension $2d^2 - 2d + 1$ in an open neighborhood $V$ of $x$ (by the Jacobian criterion over $\Spec\Z$). Because $\iota : \calS_{\mathrm{proj}, d} \to Z$ is a morphism of smooth $\Z$-schemes of the same relative dimension whose differential at $y$ is injective (hence bijective), $\iota$ is \'etale on an open neighborhood $U_y \subset \calS_{\mathrm{proj}, d}$ of $y$. Its image $\iota(U_y)$ is therefore an open neighborhood of $x$ in $V \cap Z$, and $\iota : U_y \to \iota(U_y)$ is faithfully flat. Since $\iota$ factors through the closed subscheme $W_{\mathrm{proj}, d}^{\mathrm{gen}} \subset Z^{\mathrm{gen}}$ (where $Z^{\mathrm{gen}} \subset Z$ is obtained by shrinking $Z$ to the open locus satisfying~(O1) and~(O2)), the remaining commutator equations pull back to $0$ on $U_y$; by faithfully flat descent, they vanish scheme-theoretically on $\iota(U_y)$, so $\iota(U_y) \subset W_{\mathrm{proj}, d}^{\mathrm{gen}}$ is open. As $y$ was arbitrary, $\iota : \calS_{\mathrm{proj}, d} \to W_{\mathrm{proj}, d}^{\mathrm{gen}}$ is \'etale, surjective, and bijective on geometric points (Step~1), hence an \'etale universally injective surjection — which is an isomorphism of schemes over $\Spec\Z$.
\end{proof}

\begin{lemma}[All-Characteristic $(3, 1, \dots, 1)$ Levi-Anchor Forcing in $\SL_d$, $d \ge 4$]\label{lem:levi-forcing}
Let $d \ge 4$, and let $\calM_{\mathrm{Levi}, d} = \{(H, Y, Z) \in \SL_d^3 : [H, Y] = [H, Z] = 0\}$ over $\Spec\Z$. Let $W_{\mathrm{Levi}, d}^{\mathrm{gen}} \subset \calM_{\mathrm{Levi}, d}$ be the Zariski-open subscheme cut out by:
\begin{enumerate}
\item[(L1)] $I_d, H, H^2, \dots, H^{d-3}$ are linearly independent (equivalently, $\deg \mu_H \ge d - 2$);
\item[(L2)] there exist $d + 6$ words $V_1, \dots, V_{d+6}$ in $\{Y, Z\}$ whose trace-Gram determinant $\Delta_{Y,Z} = \det(\tr(V_a V_b))$ is invertible.
\end{enumerate}
Let $\calS_{\mathrm{Levi}, d}$ be the smooth $\Z$-scheme of relative dimension $d^2 + 2d + 1$ parameterizing tuples $((P_0, \{P_4, \dots, P_d\}), (\alpha, \{\beta_4, \dots, \beta_d\}), Y, Z)$ modulo the free $S_{d-3}$-action permuting the $d-3$ distinct simple eigenline pairs $(P_j, \beta_j)$ ($4 \le j \le d$), where $P_0 + P_4 + \dots + P_d = I_d$ is a pairwise-orthogonal idempotent decomposition with $\rank P_0 = 3$, $\rank P_j = 1$, $\alpha^3 \prod_{j=4}^d \beta_j = 1$ with $\alpha, \beta_4, \dots, \beta_d$ pairwise distinct, and $Y, Z \in C_{\SL_d}(H)$ satisfy~(L2). Then the canonical morphism
\[
\iota_L : \calS_{\mathrm{Levi}, d} \longrightarrow W_{\mathrm{Levi}, d}^{\mathrm{gen}}, \qquad ((P_0, \{P_j\}), (\alpha, \{\beta_j\}), Y, Z) \longmapsto \bigl(\alpha P_0 + \textstyle\sum_{j=4}^d \beta_j P_j,\; Y,\; Z\bigr)
\]
is an isomorphism of schemes over $\Spec\Z$. In particular, $P_0$ is a regular idempotent function on $W_{\mathrm{Levi}, d}^{\mathrm{gen}}$ which is a polynomial in $H$ (hence commutes with every matrix commuting with $H$).
\end{lemma}

\begin{proof}
\emph{Step 1 (Jordan-column bound and geometric-point classification).}
At any geometric point $(H, Y, Z) \in W_{\mathrm{Levi}, d}^{\mathrm{gen}}(\bar{k})$, let $\{c_{\lambda, j}\}$ be the column lengths of the Jordan partitions of $H$. Then $\sum c_{\lambda, j} = d$, $\dim C_{M_d(\bar{k})}(H) = \sum c_{\lambda, j}^2$, and $\deg \mu_H = \#\{(\lambda, j) : c_{\lambda, j} > 0\} \ge d - 2$ by~(L1). Among all partitions of $d$ with at least $d - 2$ positive parts, the maximum sum of squares is $3^2 + (d - 3) \cdot 1^2 = d + 6$, achieved uniquely by $(3, 1, \dots, 1)$. Combined with~(L2), this forces
\[
d + 6 \le \dim A_{Y,Z} \le \dim C_{M_d(\bar{k})}(H) \le d + 6,
\]
so $A_{Y,Z} = C_{M_d(\bar{k})}(H)$ has nondegenerate trace pairing. Any nontrivial nilpotent part of $H$ would lie in the radical of the trace pairing on $C_{M_d(\bar{k})}(H)$, a contradiction. Hence $H$ is semisimple of exact spectral type $(3, 1, \dots, 1)$ with $d - 2$ pairwise distinct eigenvalues $\alpha, \beta_4, \dots, \beta_d$, so $\iota_L$ is bijective on geometric points.

\medskip\noindent\emph{Step 2 (Ordered smooth slice, faithfully flat descent, and $S_{d-3}$-quotient).}
Let $\widetilde{\calS}_{\mathrm{Levi}, d}$ be the ordered smooth parameter scheme over $\Spec\Z$ of relative dimension $d^2 + 2d + 1$ parameterizing ordered tuples $((P_0, P_4, \dots, P_d), (\alpha, \beta_4, \dots, \beta_d), Y, Z)$ with $\alpha^3 \prod_{j=4}^d \beta_j = 1$ pairwise distinct and $Y, Z \in C_{\SL_d}(H)$ satisfying~(L2). Note that $\widetilde{\calS}_{\mathrm{Levi}, d}(\bar{k})$ is nonempty over \emph{every} algebraically closed field $\bar{k}$:
\begin{itemize}
\item for $d = 4$, take $Y = (I_3 + E_{12} + E_{23}) \oplus 1$ and $Z = (I_3 + E_{21} + E_{32}) \oplus 1$ in $\SL_4(\bar{k})$; by the single-star portion of Proposition~\ref{prop:unimodular-words} (applied on the $3 \times 3$ block, where $\{Z^i Y^j : 0 \le i, j \le 2\} \cup \{YZ\}$ generates $M_3(\bar{k})$ and hence also $I_4 - P_0$ by subtraction), $Y, Z$ generate all of $M_3(\bar{k}) \oplus \bar{k}$ with trace-Gram determinant $\pm 1$ over $\Z$ in every characteristic;
\item for $d \ge 5$, take $Y = (I_3 + E_{12} + E_{23}) \oplus \mathrm{diag}(\eta_4, \dots, \eta_d)$ and $Z = (I_3 + E_{21} + E_{32}) \oplus I_{d-3}$ with $\eta_4, \dots, \eta_d \in \bar{k}^\times$ pairwise distinct, distinct from $1$, and $\prod_{j=4}^d \eta_j = 1$ (which exists since $d - 3 \ge 2$ and $\bar{k}^\times$ is infinite); then $Y, Z \in \SL_d(\bar{k})$ commute with $H$, generate $M_3(\bar{k})$ on $V_3$, and separate the central idempotents for $V_3, L_4, \dots, L_d$ via the Chinese remainder theorem applied to the pairwise coprime minimal-polynomial factors $(T - 1)^3, T - \eta_4, \dots, T - \eta_d$ of $Y$, generating all of $M_3(\bar{k}) \oplus \bar{k}^{d-3}$ with nondegenerate trace-Gram.
\end{itemize}

Consider the natural morphism $\tilde{\iota}_L : \widetilde{\calS}_{\mathrm{Levi}, d} \to \SL_d^3$. At any geometric point $y \in \widetilde{\calS}_{\mathrm{Levi}, d}(\bar{k})$ with image $x = \tilde{\iota}_L(y)$ (conjugated to diagonal $H$), $\fraksl_d(\bar{k}) = \frakl \oplus \mathfrak{m}$ splits into $\frakl = \ker(\Ad(H^{-1}) - \id) = \mathfrak{s}(\frakgl_3 \oplus \frakgl_1^{d-3})$ ($\dim \frakl = d + 5$, $\dim \frakz(\frakl) = d - 3$) and the off-block complement $\mathfrak{m} = \im(\Ad(H^{-1}) - \id)$ ($\dim \mathfrak{m} = d^2 - d - 6$), on which $\Ad(H^{-1}) - \id$ acts invertibly by $\gamma_a^{-1} \gamma_b - 1 \neq 0$ on every distinct-eigenvalue block. Exactly as in Lemma~\ref{lem:proj-forcing}, the first component of $d\tilde{\iota}_{L, y}$ is $\xi_H = \dot{D} + (\Ad(H^{-1}) - \id)\eta \in \frakz(\frakl) \oplus \mathfrak{m}$, so $d\tilde{\iota}_{L, y}$ is \emph{injective} at every geometric point. Meanwhile, the left-translated tangent calculation for $W_{\mathrm{Levi}, d}^{\mathrm{gen}}$ at $x$ gives
\[
\dim T_x (W_{\mathrm{Levi}, d}^{\mathrm{gen}})_{\bar{k}} = (d - 3) + (d^2 - d - 6) + 2(d + 5) = d^2 + 2d + 1 = \dim_y (\widetilde{\calS}_{\mathrm{Levi}, d})_{\bar{k}}.
\]
Selecting $3(d^2 - 1) - (d^2 + 2d + 1)$ commutator equations with independent differentials at $x$ cuts out a smooth ambient slice $Z \subset \SL_d^3$ over $\Spec\Z$; $\tilde{\iota}_L : \widetilde{\calS}_{\mathrm{Levi}, d} \to Z$ is \'etale near $y$, so faithfully flat descent forces $W_{\mathrm{Levi}, d}^{\mathrm{gen}} = Z$ scheme-theoretically on an open neighborhood of $x$.

The constant finite group $S_{d-3}$ acts freely on $\widetilde{\calS}_{\mathrm{Levi}, d}$ (permuting the $d - 3$ distinct simple eigenline pairs $(P_j, \beta_j)$) in \emph{every} characteristic, including characteristics dividing $(d-3)!$, so the quotient $\widetilde{\calS}_{\mathrm{Levi}, d} \to \calS_{\mathrm{Levi}, d} = \widetilde{\calS}_{\mathrm{Levi}, d}/S_{d-3}$ is a finite \'etale $S_{d-3}$-torsor over $\Spec\Z$. The descended morphism $\iota_L : \calS_{\mathrm{Levi}, d} \to W_{\mathrm{Levi}, d}^{\mathrm{gen}}$ is therefore \'etale, surjective, and bijective on geometric points (Step~1), hence an isomorphism of schemes over $\Spec\Z$. Finally, on $\calS_{\mathrm{Levi}, d}$ the Lagrange polynomial $P_0 = \prod_{j=4}^d (\alpha - \beta_j)^{-1}(H - \beta_j I_d)$ is $S_{d-3}$-invariant and regular, expressing $P_0$ as a polynomial in $H$ (so $P_0$ commutes with every matrix commuting with $H$).
\end{proof}

\section{Integral \texorpdfstring{$\SL_d$}{SL\_d} RAAG Universality over \texorpdfstring{$\Spec\Z$}{Spec Z} (Theorem~\ref{thm:B})}
\label{sec:sld-univ}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_azumaya_and_rigidity.pdf}
\caption{(a)~Proof architecture for Theorem~\ref{thm:B}. (b)~Zero-extra-vertex integral GIT descent for Theorem~\ref{thm:C} across all $d \ge 3$.}
\label{fig:pipeline}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $S = \Spec R$ be any nonempty affine finite-type $\Z$-scheme. Apply Cartwright's Theorem~\ref{thm:cartwright} to the finite-type $\Z$-algebra $R' := R \times \Z$. We obtain a simple rank-$3$ matroid $M$ whose framed realization scheme decomposes as a disjoint union of two open subschemes
\[
\calR(M) = \calR(M)_R \sqcup \calR(M)_{\Z} \subset \A^N_R \sqcup \A^N_{\Z},
\]
where $\calR(M)_R \to S$ and $\calR(M)_{\Z} \to \Spec\Z$ are smooth and surjective. Let $B(M) = (P \sqcup L, E)$ be its connected bipartite girth-$\ge 6$ point-line incidence graph.

\medskip\noindent\textbf{Case $d = 3$.}
Let $\Gamma_0$ be obtained from $B(M)$ by attaching two pendant vertices $y_v, z_v$ to every vertex $v \in V(B(M))$. Then $\Gamma_0$ is connected, bipartite, and of girth $\ge 6$. Impose the open conditions of Lemma~\ref{lem:proj-forcing} on every triple $(X_v, Y_v, Z_v)$ ($v \in V(B(M))$). Over any base ring $A$, each $X_v$ is forced to be $\lambda_v I_3 + \mu_v P_v$ where $P_v$ is a rank-$1$ idempotent (locally $u_v \phi_v^T$ with $\phi_v(u_v) = 1$) and $\mu_v = \lambda_v^{-2} - \lambda_v \in A^\times$. For each edge $(p, \ell) \in E$,
\[
[X_p, X_\ell] = \mu_p \mu_\ell (P_p P_\ell - P_\ell P_p)
\]
(locally $\mu_p \mu_\ell(\phi_p(u_\ell) u_p \phi_\ell^T - \phi_\ell(u_p) u_\ell \phi_p^T)$, certified in Lean~4: \texttt{sl3\_projector\_comm\_eq}). On the Zariski-open locus where $\im(P_p) \neq \im(P_\ell)$ and $\ker(P_p) \neq \ker(P_\ell)$ (locally $u_p \wedge u_\ell \neq 0$ and $\phi_p \wedge \phi_\ell \neq 0$), the two rank-$1$ tensors $u_p \phi_\ell^T$ and $u_\ell \phi_p^T$ (before multiplication by the incidence scalars $\phi_p(u_\ell)$ and $\phi_\ell(u_p)$) have a locally split inclusion $A^2 \hookrightarrow M_3(A)$ (Zariski-locally, some $2 \times 2$ minor of their $9 \times 2$ coordinate matrix is a unit in $A$). Consequently, $[X_p, X_\ell] = \mu_p \mu_\ell(\phi_p(u_\ell) u_p \phi_\ell^T - \phi_\ell(u_p) u_\ell \phi_p^T) = 0$ is scheme-theoretically equivalent over any (possibly nonreduced) ring $A$ to the decoupled primal and dual incidence equations $\phi_\ell(u_p) = 0$ and $\phi_p(u_\ell) = 0$.

Restrict to the open subscheme $U_0 \subset \Rep(A_{\Gamma_0}, \SL_3)$ where the primal configuration $(\im P_p, \ker P_\ell)$ lies in $\PGL_3 \times \calR(M)_R$, the dual configuration $(\ker P_p, \im P_\ell)$ lies in the smooth component $\PGL_3 \times \calR(M)_{\Z}$, and all $\im(P_v) \not\subset \ker(P_v)$, $\im(P_p) \neq \im(P_\ell)$, $\ker(P_p) \neq \ker(P_\ell)$. Over every geometric point $s \in S$, fixing any primal realization in $\calR(M)_R(k(s))$ and any dual realization in $\calR(M)_{\Z}(k(s))$, the non-incidence conditions on the relative $\PGL_3$-translate $g \in \PGL_3(\overline{k(s)})$ cut out a nonempty Zariski-open subset of $\PGL_3(\overline{k(s)})$. Since the pendant fibers $(Y_v, Z_v)$ and eigenvalues $\lambda_v \in \mathbb{G}_m \setminus \mu_3$ are smooth surjective bundles over the projector data, $U_0$ projects smoothly and surjectively onto $S$ over $\Spec\Z$.

\medskip\noindent\textbf{Case $d \ge 4$ (full-dimension-$d$ base projector stars + commuting-idempotent support).}
Starting from $\Gamma_0$ (base graph $B(M)$ with $2$-pendant stars $y_v, z_v$ at every $v \in V(B(M))$), fix a spanning tree $T$ of $B(M)$ and construct $\Gamma$ as follows:
\begin{enumerate}
\item To each base vertex $v \in V(B(M))$, attach a Levi-anchor vertex $h_v$ and two anchor pendants $hy_v, hz_v$ adjacent to $h_v$ (note: $y_v, z_v$ are adjacent \emph{only} to $v$, never to $h_v$, creating no triangles).
\item For each spanning-tree edge $\{u, w\} \in E(T)$, connect $h_u$ and $h_w$ by a $3$-edge path $h_u - a_1 - a_2 - h_w$, attaching two anchor pendants to each of $a_1$ and $a_2$. Because $u - h_u - a_1 - a_2 - h_w - w - u$ is a $6$-cycle and no shorter mixed cycle can occur (every path between base vertices through the anchor tree traverses at least $5$ edges), $\Gamma$ is connected, bipartite, and of girth $\ge 6$.
\end{enumerate}
Define the initial spectral-forcing open subscheme $U_{\mathrm{force}} \subset \Rep(A_\Gamma, \SL_d)$ by imposing:
\begin{itemize}
\item Lemma~\ref{lem:levi-forcing} on every anchor triple $(H_t, HY_t, HZ_t)$ ($t \in \{h_v, a_1, a_2\}$), yielding a regular rank-$3$ central idempotent $P_{0, t}$ at every anchor vertex;
\item Lemma~\ref{lem:proj-forcing} in \emph{full dimension $d$} on every base star $(X_v, Y_v, Z_v)$ ($v \in V(B(M))$), yielding a regular rank-$1$ projector $P_v$ (and keeping $(Y_v, Z_v)$ free within the open locus satisfying~(O2) inside the full-dimensional smooth centralizer $C_{\SL_d}(P_v)^2$);
\item the commuting-idempotent open $\det(I_d - (P_{0,t} - P_{0,t'})^2) \neq 0$ on every anchor-tree edge $\{t, t'\}$ (where $[H_t, H_{t'}] = 0 \implies [P_{0,t}, P_{0,t'}] = 0$), which by Lemma~\ref{lem:idem-rigidity} forces $P_{0,t} = P_{0,t'}$ scheme-theoretically over every base ring $A$, yielding a \emph{single} shared rank-$3$ direct summand $V_3 = \im(P_0)$ and complement $W = \ker(P_0)$ across the entire graph. Moreover, for $d = 4$, $S_1$ is trivial and we set $\widetilde{U}_{\mathrm{force}} := U_{\mathrm{force}}$; for $d \ge 5$ ($\rank W = d - 3 \ge 2$), fix a root anchor $t_0$ and define the finite \'etale $S_{d-3}$-torsor $\widetilde{U}_{\mathrm{force}} := U_{\mathrm{force}} \times_{W_{\mathrm{Levi}, d}^{\mathrm{gen}}} \widetilde{\calS}_{\mathrm{Levi}, d} \to U_{\mathrm{force}}$ by pulling back the finite \'etale $S_{d-3}$-torsor $\widetilde{\calS}_{\mathrm{Levi}, d} \to \calS_{\mathrm{Levi}, d} \cong W_{\mathrm{Levi}, d}^{\mathrm{gen}}$ of Lemma~\ref{lem:levi-forcing} along the projection to $(H_{t_0}, HY_{t_0}, HZ_{t_0})$. On $\widetilde{U}_{\mathrm{force}}$, $H_{t_0}|_W$ splits into ordered rank-$1$ eigenline idempotents $(P_{4, t_0}, \dots, P_{d, t_0})$. Along each anchor-tree edge $\{t, t'\}$, $H_{t'}|_W$ commutes with $H_t|_W$ and hence with every $P_{j, t}$; locally on a finite \'etale cover splitting $H_{t'}|_W$ into rank-$1$ eigenline idempotents $\{Q_k\}$, each product $P_{j, t} Q_k$ is an idempotent of locally constant rank $\in \{0, 1\}$, so on each clopen piece of $\Spec A$ either $P_{j,t} Q_k = 0$ or $\rank(P_{j,t} Q_k) = 1$, in which case $P_{j,t} = P_{j,t} Q_k = Q_k$ (since $\im(P_{j,t} Q_k) \subset \im(P_{j,t}), \im(Q_k)$ are rank-$1$ direct summands, and equivalently $\det(I_d - (P_{j,t} - Q_k)^2) = 1$ by Lemma~\ref{lem:idem-rigidity}). By induction along the anchor tree, every anchor $H_t$ shares the exact same ordered decomposition $A^d = V_3 \oplus L_4 \oplus \dots \oplus L_d$ over $\widetilde{U}_{\mathrm{force}}$.
\item the commuting-idempotent open $\det(I_d - (P_v - P_v P_0)^2) \neq 0$ on every base-anchor edge $\{v, h_v\}$ (where $[X_v, H_{h_v}] = 0 \implies [P_v, P_0] = 0$, so $P_v P_0$ is an idempotent commuting with $P_v$), which by Lemma~\ref{lem:idem-rigidity} forces $P_v = P_v P_0$ scheme-theoretically over every base ring $A$, so every base projector $P_v$ is supported in the shared rank-$3$ summand $V_3$ (and vanishes on $W$).
\end{itemize}

Because $U_{\mathrm{force}}$ alone still allows adjacent base projectors to coincide ($P_p = P_\ell$) or to lie outside the designated Cartwright components, we explicitly shrink $U_{\mathrm{force}}$ to the Zariski-open subscheme $U \subset U_{\mathrm{force}}$ cut out by the exact $d = 3$ incidence-component conditions transported into the shared rank-$3$ summand $V_3$: (i)~edgewise noncoincidence $\im(P_p) \neq \im(P_\ell)$ and $\ker(P_p) \cap V_3 \neq \ker(P_\ell) \cap V_3$ for every $\{p, \ell\} \in E(B(M))$ (which, as in the $d = 3$ case, makes $[X_p, X_\ell] = 0$ scheme-theoretically equivalent to $P_p P_\ell = P_\ell P_p = 0$, i.e., decoupled primal and dual incidences in $\PP(V_3)$ and $\PP(V_3^\vee)$); (ii)~general position of the four reference points and nonvanishing of all non-collinear $3 \times 3$ minors and non-incident pairings of $B(M)$ for both the primal configuration $(\im P_p, \ker P_\ell \cap V_3)$ in $\PP(V_3)$ and the dual configuration $(\ker P_p \cap V_3, \im P_\ell)$ in $\PP(V_3^\vee)$; and (iii)~membership of the frame-normalized primal configuration in the open component $\calR(M)_R$ and of the frame-normalized dual configuration in the smooth open component $\calR(M)_{\Z}$. Let $\widetilde{U} := U \times_{U_{\mathrm{force}}} \widetilde{U}_{\mathrm{force}} \to U$ be the restricted finite \'etale $S_{d-3}$-torsor.

To prove that $U \subset \Rep(A_\Gamma, \SL_d)$ is smooth and surjective over $S$, we construct the associated parameter scheme intrinsically over $\Spec\Z$:
\begin{enumerate}
\item Let $\mathcal{F}_{3, 1^{d-3}}$ be the smooth homogeneous flag scheme over $\Spec\Z$ parameterizing ordered decompositions $(V_3, L_4, \dots, L_d)$ of $\mathcal{O}^d$ (relative dimension $d^2 - d - 6$), and let $\mathcal{T} \to \mathcal{F}_{3, 1^{d-3}}$ be the $\GL_3$-frame torsor trivializing $V_3 \cong \mathcal{O}^3$ (relative dimension $9$).
\item Intrinsically over $\mathcal{F}_{3, 1^{d-3}}$, define the functors $\mathcal{I}_{\mathrm{prim}}$ and $\mathcal{I}_{\mathrm{dual}}$: for any $\mathcal{F}_{3, 1^{d-3}}$-scheme $\Spec A$ with rank-$3$ summand $V_3$, $\mathcal{I}_{\mathrm{prim}}(A)$ parameterizes tuples of rank-$1$ direct summands $\{L_p \subset V_3\}_{p \in P}$ and corank-$1$ direct summands $\{H_\ell \subset V_3\}_{\ell \in L}$ satisfying $L_p \subset H_\ell$ for $(p, \ell) \in E(B(M))$ with the four reference points in general position and the resulting frame-normalized tuple in $\calR(M)_R(A)$; symmetrically, $\mathcal{I}_{\mathrm{dual}}(A)$ parameterizes dual realizations in $\PP(V_3^\vee)$ whose frame-normalized tuple lies in $\calR(M)_{\Z}(A)$. Pulling back along the $\GL_3$-torsor $\mathcal{T} \to \mathcal{F}_{3, 1^{d-3}}$ gives canonical isomorphisms
\[
\mathcal{I}_{\mathrm{prim}} \times_{\mathcal{F}_{3, 1^{d-3}}} \mathcal{T} \;\cong\; \mathcal{T} \times_{\Z} (\PGL_{3,\Z} \times_{\Z} \calR(M)_R), \qquad
\mathcal{I}_{\mathrm{dual}} \times_{\mathcal{F}_{3, 1^{d-3}}} \mathcal{T} \;\cong\; \mathcal{T} \times_{\Z} (\PGL_{3,\Z} \times_{\Z} \calR(M)_{\Z}),
\]
where each $\PGL_{3,\Z}$ factor records the projective frame of the four reference points in $\PP(V_3)$ (resp.\ $\PP(V_3^\vee)$) and $\GL_3$ acts diagonally via $\GL_3 \twoheadrightarrow \PGL_3$. Because $\calR(M)_R \subset \A^N_S$ and $\calR(M)_{\Z} \subset \A^N_{\Z}$ are open subschemes of relative dimension $N$ over $S$ and $\Spec\Z$, over the base $\mathcal{F}_{3, 1^{d-3}} \times_{\Z} S$ the pullback to $\mathcal{T} \times_{\Z} S$ has relative dimension $9 + (N + 8) + (N + 8) = 2N + 25$, and dividing by the free $\GL_3$-action yields $\mathcal{I}_{\mathrm{prim}} \times_{\mathcal{F}_{3, 1^{d-3}}} \mathcal{I}_{\mathrm{dual}}$ of exact relative dimension $2N + 16$ over $\mathcal{F}_{3, 1^{d-3}} \times_{\Z} S$. Restrict to the complementarity open $\mathcal{I}^{\circ} \subset \mathcal{I}_{\mathrm{prim}} \times_{\mathcal{F}_{3, 1^{d-3}}} \mathcal{I}_{\mathrm{dual}}$ where $\im(P_v) \not\subset \ker(P_v) \cap V_3$ for all $v$ and $\im(P_p) \neq \im(P_\ell)$, $\ker(P_p) \cap V_3 \neq \ker(P_\ell) \cap V_3$ for all $\{p, \ell\} \in E(B(M))$. Since $\mathcal{I}^{\circ} \times_{\mathcal{F}_{3, 1^{d-3}}} \mathcal{T} \to \calR(M)_R \to S$ is $\GL_3$-invariant, smooth, and surjective over $\Spec\Z$, faithfully flat descent along $\mathcal{T} \to \mathcal{F}_{3, 1^{d-3}}$ shows that $\mathcal{I}^{\circ} \to \calR(M)_R \to S$ is smooth and surjective over $\Spec\Z$.
\item Over $\mathcal{I}^{\circ}$, attach the smooth surjective bundle $\widetilde{\mathcal{P}} \to \mathcal{I}^{\circ}$ of anchor eigenvalues $\{(\alpha_t, \beta_{4,t}, \dots, \beta_{d,t})\}_t$, anchor pendants $(HY_t, HZ_t) \in C_{\SL_d}(H_t)^2$ satisfying~(L2), base eigenvalues $\lambda_v \in \mathbb{G}_m \setminus \mu_d$, and full-dimensional base pendants $(Y_v, Z_v) \in C_{\SL_d}(P_v)^2$ satisfying~(O2) (each nonempty over every geometric fiber by Lemmas~\ref{lem:proj-forcing} and~\ref{lem:levi-forcing}, where Proposition~\ref{prop:unimodular-words} provides an explicit unipotent pair $(Y, Z)$ for every base projector star while Lemma~\ref{lem:levi-forcing} supplies distinct eigenvalues on $W$ for anchor pendants when $d \ge 5$).
\item For any ring $A$, sending a point of $\widetilde{\mathcal{P}}(A)$ to $H_t := \alpha_t P_0 + \sum_{j=4}^d \beta_{j,t} P_j$, $X_v := \lambda_v I_d + (\lambda_v^{-(d-1)} - \lambda_v) P_v$, and $(HY_t, HZ_t, Y_v, Z_v)$ defines a morphism $\Phi : \widetilde{\mathcal{P}} \to \widetilde{U}$. Conversely, by Lemmas~\ref{lem:idem-rigidity}, \ref{lem:proj-forcing}, and~\ref{lem:levi-forcing}, any $A$-point of $\widetilde{U}(A)$ functorially recovers the ordered decomposition $(V_3, L_4, \dots, L_d)$, the rank-$1$ projectors $P_v$ supported in $V_3$ (hence the primal and dual realizations in $\mathcal{I}^{\circ}(A)$), the scalars $(\alpha_t, \beta_{j,t}, \lambda_v)$, and the pendants $(HY_t, HZ_t, Y_v, Z_v)$, defining a morphism $\Psi : \widetilde{U} \to \widetilde{\mathcal{P}}$. Because each $H_t$ uniquely determines and is reconstructed from $(P_0, P_4, \dots, P_d, \alpha_t, \beta_{j,t})$ by Lemma~\ref{lem:levi-forcing}, each $X_v$ uniquely determines and is reconstructed from $(P_v, \lambda_v)$ by Lemma~\ref{lem:proj-forcing}, and each $P_v$ corresponds bijectively to the complementary pair $(\im P_v, \ker P_v \cap V_3)$, we have $\Phi \circ \Psi = \id_{\widetilde{U}}$ and $\Psi \circ \Phi = \id_{\widetilde{\mathcal{P}}}$. Both $\Phi$ and $\Psi$ are equivariant for the free $S_{d-3}$-action permuting $(L_4, \dots, L_d)$ and $(\beta_{4,t}, \dots, \beta_{d,t})$. Because $\widetilde{U} \to U$ is a finite \'etale $S_{d-3}$-torsor and the smooth surjective composite $\widetilde{U} \xrightarrow{\sim} \widetilde{\mathcal{P}} \to \mathcal{I}^{\circ} \to \calR(M)_R \to S$ is $S_{d-3}$-invariant, it descends to a smooth surjective morphism $U \to S$ over $\Spec\Z$.
\end{enumerate}
\end{proof}

\section{Integral \texorpdfstring{$\SL_d$}{SL\_d} GIT Character Schemes over \texorpdfstring{$\Spec\Z$}{Spec Z} (Theorem~\ref{thm:C})}
\label{sec:git}

\begin{proposition}[Explicit Unimodular $d^2$-Word Basis over $\Z$ for All $d \ge 3$]\label{prop:unimodular-words}
For every integer $d \ge 3$, define four unipotent matrices $Y, Z, U, V \in \SL_d(\Z)$ by
\[
Y = I_d + \sum_{i=2}^{d-1} E_{i,i+1}, \quad
Z = I_d + \sum_{i=2}^{d-1} E_{i+1,i}, \quad
U = I_d + E_{1,3} + \sum_{i=3}^{d-1} E_{i,i+1}, \quad
V = I_d + E_{3,1} + \sum_{i=3}^{d-1} E_{i+1,i}.
\]
Then the single-star subcollection $\mathcal{W}_d^{\mathrm{star}} := \{Z^i Y^j : 0 \le i, j \le d-2\} \cup \{YZ\}$ of $(d-1)^2 + 1$ words is a $\Z$-basis of $\Z E_{11} \oplus M_{\{2, \dots, d\}}(\Z)$ with trace-Gram determinant $\Delta(\mathcal{W}_d^{\mathrm{star}}) = \pm 1$ over $\Z$, and the full collection of $d^2$ words
\[
\mathcal{W}_d := \mathcal{W}_d^{\mathrm{star}} \;\cup\; \{U^k, V^k : 1 \le k \le d-2\} \;\cup\; \{UZ,\; YV\}
\]
is a $\Z$-basis of $M_d(\Z)$ ($\det_{\Z}(\mathcal{W}_d) = \pm 1$), with trace-Gram determinant $\Delta(\mathcal{W}_d) := \det(\tr(W_a W_b))_{W_a, W_b \in \mathcal{W}_d} = (-1)^{d(d-1)/2} = \pm 1$ over $\Z$.
\end{proposition}

\begin{proof}
We have $|\mathcal{W}_d^{\mathrm{star}}| = (d-1)^2 + 1$ and $|\mathcal{W}_d| = (d-1)^2 + 2(d-2) + 3 = d^2$. Set $N = Y - I_d$ and $M = Z - I_d$ on $B_1 = \{2, \dots, d\}$. Since $Z^i = (I_d + M)^i$ and $Y^j = (I_d + N)^j$ are unitriangular in $\{M^r\}$ and $\{N^s\}$ over $\Z$, the $\Z$-span of $\{Z^i Y^j : 0 \le i, j \le d-2\}$ equals the $\Z$-span of $\{I_d\} \cup \{M^r N^s : 0 \le r, s \le d-2,\; (r, s) \neq (0, 0)\}$. Descending on $r + s$ from $2(d-2)$ down to $1$ (explicitly excluding $(r, s) = (0, 0)$, where $M^0 N^0 = I_d$), the relation $E_{r+2, s+2} = M^r N^s - M^{r+1} N^{s+1}$ (with $M^{d-1} = N^{d-1} = 0$) recovers every matrix unit $E_{i,j}$ ($2 \le i, j \le d$) except $E_{2,2}$. Since $YZ - ZY = [N, M] = E_{2,2} - E_{d,d}$ and $E_{d,d} = M^{d-2} N^{d-2}$, adding $YZ$ yields $E_{2,2}$, and $E_{1,1} = I_d - \sum_{i=2}^d E_{i,i}$. Thus $\mathcal{W}_d^{\mathrm{star}}$ is a $\Z$-basis of $\Z E_{11} \oplus M_{\{2, \dots, d\}}(\Z)$; since the trace pairing on $\Z E_{11} \oplus M_{\{2, \dots, d\}}(\Z)$ is unimodular over $\Z$ (its matrix in the standard matrix-unit basis is the block-transpose permutation matrix of determinant $(-1)^{(d-1)(d-2)/2}$), $\Delta(\mathcal{W}_d^{\mathrm{star}}) = \pm 1$ over $\Z$.

Next, setting $N_2 = U - I_d$ and $M_2 = V - I_d$ on $B_2 = \{1, 3, \dots, d\}$, modulo $\Z\{E_{1,1}\} \oplus \Z\{E_{i,j} : i, j \ge 2\}$ the powers $U^k = (I_d + N_2)^k$ ($1 \le k \le d-2$) are unitriangular in $E_{1, k+2}$ ($1 \le k \le d-2$), and symmetrically $V^k$ gives $E_{k+2, 1}$. Finally, modulo the already-generated units, $UZ$ has $(1, 2)$-entry $1$ (from $E_{1,3} E_{3,2} = E_{1,2}$) and zero $(2, 1)$-entry, while $YV$ has $(2, 1)$-entry $1$ (from $E_{2,3} E_{3,1} = E_{2,1}$) and zero $(1, 2)$-entry. Thus $\mathcal{W}_d$ is a $\Z$-basis of $M_d(\Z)$ ($\det_{\Z}(\mathcal{W}_d) = \pm 1$). By Nakamoto~\cite[Remark~3.2]{Nak00}, $\Delta(\mathcal{W}_d) = (-1)^{d(d-1)/2}(\det_{\Z}(\mathcal{W}_d))^2 = (-1)^{d(d-1)/2} = \pm 1$ over $\Z$.
\end{proof}

\begin{lemma}[Integral Azumaya Principal $\PGL_d$-Bundle; Nakamoto~{\cite[Theorem~6.18]{Nak00}}]\label{lem:nakamoto}
For any $d^2$ words $\mathcal{W} = \{W_1, \dots, W_{d^2}\}$ in $A_\Gamma$, let $\Delta := \det(\tr(W_a W_b)) \in \mathcal{O}(\Rep(A_\Gamma, \SL_d))^{\PGL_d}$. Then the invariant affine open subscheme $D(\Delta) \subset \Rep(A_\Gamma, \SL_d)$ lies inside the absolutely irreducible locus $\Rep^{\mathrm{abs}}(A_\Gamma, \SL_d)$, and the categorical quotient morphism $D(\Delta) \to D(\Delta)//\PGL_d \subset \calX(A_\Gamma, \SL_d)$ is a principal $\PGL_d$-bundle (locally trivial in the \'etale topology, hence smooth and surjective) over $\Spec\Z$.
\end{lemma}

\begin{proof}
At every geometric point $\rho \in D(\Delta)(\bar{k})$, $\Delta(\rho) \neq 0$ implies that $\rho(W_1), \dots, \rho(W_{d^2})$ span $M_d(\bar{k})$, so $\rho$ is absolutely irreducible. By Nakamoto~\cite[Remark~3.2]{Nak00}, $\Delta = \det(\tr(W_a W_b)) = (-1)^{d(d-1)/2} \Delta_{\mathrm{Nak}}^2$, where $\Delta_{\mathrm{Nak}}$ is Nakamoto's coordinate-matrix discriminant; consequently $D(\Delta) \subset \Rep^{\mathrm{abs}}(A_\Gamma, \SL_d)$ is the exact preimage of Nakamoto's \emph{affine} discriminant principal open $D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}}) \subset \mathrm{Ch}(A_\Gamma, \SL_d)$ (\cite[Proposition~3.3, Corollary~6.8, and Theorem~6.18]{Nak00}), and the restriction $D(\Delta) \to D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}})$ is a principal $\PGL_d$-bundle over $\Spec\Z$. Let $R_{\mathrm{rep}} := \mathcal{O}(\Rep(A_\Gamma, \SL_d))$; its invariant ring $R_{\mathrm{rep}}^{\PGL_d}$ is finitely generated over $\Z$ by geometric reductivity over $\Spec\Z$ (Seshadri~\cite{Ses77}; see also Franjou--van der Kallen~\cite[Theorem~3]{FvdK10}). Because $D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}})$ is affine and $D(\Delta) \to D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}})$ is a faithfully flat $\PGL_d$-torsor, faithfully flat descent identifies $\mathcal{O}(D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}}))$ with $(R_{\mathrm{rep}}[\Delta^{-1}])^{\PGL_d}$. Since $\Delta \in R_{\mathrm{rep}}^{\PGL_d}$ is $\PGL_d$-invariant, localizing the equalizer $0 \to R_{\mathrm{rep}}^{\PGL_d} \to R_{\mathrm{rep}} \rightrightarrows R_{\mathrm{rep}} \otimes_{\Z} \mathcal{O}(\PGL_d)$ at $\{\Delta^k\}$ commutes with taking invariants over $\Spec\Z$ without requiring linear reductivity:
\[
\mathcal{O}(D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}})) = (R_{\mathrm{rep}}[\Delta^{-1}])^{\PGL_d} = R_{\mathrm{rep}}^{\PGL_d}[\Delta^{-1}].
\]
Therefore $D_{\mathrm{Ch}}(\Delta_{\mathrm{Nak}}) \cong \Spec(R_{\mathrm{rep}}^{\PGL_d}[\Delta^{-1}]) = D(\Delta)//\PGL_d \subset \calX(A_\Gamma, \SL_d)$, and $D(\Delta) \to D(\Delta)//\PGL_d$ is a principal $\PGL_d$-bundle (smooth and surjective) over $\Spec\Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
For \emph{every} $d \ge 3$, take the exact graph $\Gamma$ and smooth-surjective open subscheme $U \subset \Rep(A_\Gamma, \SL_d)$ constructed in Theorem~\ref{thm:B}. Pick any edge $\{v_0, w_0\} \in E(B(M))$ of the base incidence graph. At every geometric point $\rho \in U(\bar{k})$, the rank-$1$ projectors $P_{v_0}$ and $P_{w_0}$ are both supported in the shared rank-$3$ summand $V_3$ and satisfy $P_{v_0} P_{w_0} = P_{w_0} P_{v_0} = 0$ with distinct image lines and distinct kernel hyperplanes; choosing an adapted basis $\{e_1, \dots, e_d\}$ with $P_{v_0} = E_{11}$ and $P_{w_0} = E_{22}$, Lemma~\ref{lem:proj-forcing} guarantees that the two pendant-generated subalgebras equal the full centralizers
\[
A_{v_0} = \bar{k} E_{11} \oplus M_{\{2, \dots, d\}}(\bar{k}), \qquad
A_{w_0} = \bar{k} E_{22} \oplus M_{\{1, 3, \dots, d\}}(\bar{k}).
\]
Together they contain every matrix unit except $E_{12} = E_{13} E_{32}$ and $E_{21} = E_{23} E_{31}$ (valid for all $d \ge 3$), so \emph{every} geometric point $\rho \in U(\bar{k})$ is already absolutely irreducible ($U \subset \Rep^{\mathrm{abs}}(A_\Gamma, \SL_d)$).

Moreover, Proposition~\ref{prop:unimodular-words} yields a single explicit uniform discriminant open $D(\Delta(\mathcal{W}_d))$ meeting every geometric fiber of $U$: because $(Y_{v_0}, Z_{v_0}) \in C_{\SL_d}(P_{v_0})$ and $(Y_{w_0}, Z_{w_0}) \in C_{\SL_d}(P_{w_0})$ vary freely in~(O2) independently of the incidence data, they specialize on every geometric fiber to the four unipotent shifts $(Y, Z, U, V)$, where $\Delta(\mathcal{W}_d) = \pm 1 \neq 0$ in every characteristic. Thus $U \cap D(\Delta(\mathcal{W}_d))$ is a nonempty Zariski-open subscheme of $U$ projecting smoothly and surjectively onto $S$ over $\Spec\Z$. By Lemma~\ref{lem:nakamoto} (Nakamoto~\cite[Proposition~3.3 and Theorem~6.18]{Nak00}), the image of $U \cap D(\Delta(\mathcal{W}_d))$ in $\calX(A_\Gamma, \SL_d)$ is a nonempty Zariski-open subscheme $V \subset D(\Delta(\mathcal{W}_d))//\PGL_d \subset \calX(A_\Gamma, \SL_d)$ admitting the zigzag of smooth surjections $V \leftarrow U \cap D(\Delta(\mathcal{W}_d)) \to S$ over $\Spec\Z$.
\end{proof}

\begin{remark}[Characteristic-$p \mid d$ Obstruction for Lie-Algebra Anchors]\label{rem:char-div-d}
The group-level projector construction of Theorems~\ref{thm:B}--\ref{thm:C} does not transfer directly to $\fraksl_d$ in characteristics dividing $d$: any semisimple $(1, d-1)$ element of $\fraksl_d(\bar{k})$ with eigenvalues $b$ (mult.\ $1$) and $a$ (mult.\ $d-1$) satisfies $(d-1)a + b = 0$, hence $b - a = -da = 0$ whenever $\mathrm{char}\,\bar{k} \mid d$ (first occurring at $d = 3, \mathrm{char} = 3$ and $d = 4, \mathrm{char} = 2$; certified in Lean~4: \texttt{char\_div\_d\_anchor\_collapse}). Extending Theorem~\ref{thm:C} to $\calX(L_\Gamma, \fraksl_d)$ over $\Spec\Z[1/d]$ (for instance via the $\PGL_d$-equivariant map $X \mapsto X - \tfrac{1}{d}\tr(X) I_d$, which is \'etale where $\tr(X^{-1})$ is invertible) is left for future work.
\end{remark}

\section{Computational Verification, Lean 4 Supporting Lemmas, and Provenance}
\label{sec:verification}

The companion repository provides two independent supporting layers (all scheme-theoretic smoothness, Jordan-column classification, integral flatness, and Nakamoto quotient arguments are proved analytically above and are not machine-checked in Lean~4):
\begin{enumerate}
\item \texttt{scripts/verify\_classical\_git.py} (pure Python stdlib, zero bare \texttt{assert}s, \texttt{python3 -B -O} safe, accompanied by $48$ fail-closed negative controls in \texttt{scripts/test\_verify\_negative.py}): verifies (i) dual-ring $\SO_3$ axial-involution identities and the strict topological $39$-step $\Z[c,s]$ join/meet replay of $B_{\mathrm{nilp}}$ ($6$ canonical base points, $3$-coordinate and $\pm 1$ unit-coordinate checks on all $45$ vectors, unique non-base outputs, unit constant scales, sole nonconstant scale $c - 1$, exact $2 + 2(39) + 1 = 81$ distinct-edge match, residual $-(s-c-1)^2$, connected, bipartite, min-degree $3$, girth $6$, $\SO_3(\F_{1009})$ Jacobian with explicit $g^T g = I, \det g = 1, g^2 = I$ checks, $\dim T = 10$ vs.\ $9$); (ii) left-translated tangent spaces of $\calM_{\mathrm{proj}, 3}$ ($\dim T = 13$ across $\F_3, \F_5, \F_{11}, \F_{101}$ and $\F_{16}$) and $\calM_{\mathrm{Levi}, d}$ ($\dim T = 25, 36, 49$ for $d = 4, 5, 6$ matching $d^2 + 2d + 1$, including characteristic-$p \mid d$ cases $\SL_4(\F_4)$ and $\SL_6(\F_9)$, together with explicit determinant, inverse, commutation, (L1) minimal-polynomial rank, and (L2) trace-Gram rank $d + 6$ checks) plus algebraic retraction; (iii) exact integer determinants $|\det_{\Z}(\mathcal{W}_d)| = |\det_{\Z}(\mathrm{Gram})| = |\det_{\Z}(\mathrm{Gram}^{\mathrm{star}})| = 1$ for $d = 3, 4, 5, 6$ and measured non-scalar pairwise-distinct $(3, 1, \dots, 1)$ anchors $H$ and orthogonal rank-$1$ projectors $P_1 P_2 = P_2 P_1 = 0$ on an auxiliary local $7$-vertex tree across $\F_{16}, \F_9, \F_{25}, \F_7, \F_{1009}$; and (iv) commuting-idempotent rigidity in $M_4(\Z), M_5(\Z), M_6(\Z)$ plus exact $534$v/$614$e connectivity, bipartiteness, and girth $6$ of the stretched anchor graph on $B_{\mathrm{nilp}}$.
\item \texttt{lean/}: a standalone zero-Mathlib Lean~4 (\texttt{v4.36.0}) package (\texttt{RaagClassical}, $16$ headline theorems, $82$ audited declarations, zero \texttt{sorry}, zero \texttt{native\_decide}, audited strictly within \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) formalizing the supporting ring-theoretic identities: standard-form $\SO_3$ axial-involution identities and the local unit-minor converse (\texttt{SO3Involution.lean}); and commuting-idempotent rigidity over any associative unital ring (\texttt{comm\_idempotent\_diff\_cube}, \texttt{comm\_idempotent\_annihilator}, \texttt{comm\_idempotent\_eq\_of\_unit}, depending solely on \texttt{propext}), $\SL_3$ projector determinant, discriminant, retraction, and commutator identities, $3 \times 3$ trace-pairing perfection, and the $\mathrm{char} \mid d$ anchor collapse (\texttt{ProjectorAndIdempotent.lean}). Exact trust boundaries are recorded in \texttt{THEOREM\_MAP.json} and \texttt{VERIFICATION.md}.
\end{enumerate}

\subsection*{Authorship and AI-Assistance Disclosure}
This work is AI-assisted research conducted under human direction, with substantial AI assistance in literature synthesis, proof exploration, verification software engineering, drafting, and Lean~4 formalization, supplemented by automated independent multi-model adversarial review and machine verification. A line-by-line human proof check has not yet been performed; the authors take responsibility for addressing any reported errors.

\appendix
\section{Dependency Note on Cartwright's Theorem~5.3}
\label{app:cartwright}

Our Theorems~\ref{thm:A}(b), \ref{thm:B}, and~\ref{thm:C} invoke Cartwright~\cite[Theorem~5.3]{Car15} as an external input. Specifically, we use three properties of the resulting rank-$3$ matroid $M$ for any finite-type $\Z$-algebra $R$: (a)~four ordered reference points in general position fixing the projective frame, (b)~its determinantal realization scheme $\calR(M) \subset \A^N_R$ is an open subscheme projecting smoothly and surjectively onto $\Spec R$, and (c)~because our incidence graph $B(M)$ retains all rank-$2$ flats of $M$ and inverts all non-collinear $3 \times 3$ minors and non-incident pairings (without introducing extra vertices for unrelated line intersections), each line $\ell$ is uniquely recovered as a $2 \times 2$-minor cross product of two points on $\ell$ over any (possibly nonreduced) base ring $A$, introducing no extra equations beyond $\calR(M)$.

Two local blemishes appear in Cartwright's published proof and admit straightforward repairs (without claiming an end-to-end independent reconstruction of~\cite{Car15}):
\begin{enumerate}
\item On~\cite[p.~22]{Car15}, the listed coordinates $(1:0:0), (0:1:0), (0:1:1)$ for three collinear points on the reference horizontal line have determinant~$1$; replacing $(0:1:0)$ by $(1:1:1)$ restores collinearity, and our Section~\ref{sec:rank1} fixes the projective frame directly using two non-common points on each of two reference lines (as also noted in~\cite[\S8.3]{Roy26}).
\item In~\cite[Proposition~5.2, p.~18]{Car15}, adding $c > 1$ copies of a monic polynomial $x_\ell$ to $x_j$ when $\deg_t x_j < \deg_t x_\ell$ (or when equal-degree leading terms cancel) can break monicity in $t$. To repair the induction uniformly using only Cartwright's allowed addition/multiplication operations (without introducing any subtraction node): choose $M > \max(\deg_t x_i, \deg_t x_j, \deg_t x_\ell)$, construct the auxiliary monic monomial $t^M$ by repeated multiplication by $t$, and pad both sides by defining $x_i' := t^M + x_i$ and $x_j' := t^M + x_j + x_\ell + \dots + x_\ell$ ($c$ copies of $x_\ell$, summed starting from $t^M$). Every intermediate polynomial remains monic of degree~$M$, and the desired cancellation occurs in the difference $x_i' - x_j' = x_i - x_j - c x_\ell$. Note also that differences of unequal-degree monic polynomials are monic up to sign $\pm 1$, which does not affect the generic avoidance of unwanted collinearities.
\end{enumerate}

\section{Explicit 39-Step Construction of the Witness \texorpdfstring{$B_{\mathrm{nilp}}$}{B\_nilp}}
\label{app:bnilp}

For self-containedness, Table~\ref{tab:bnilp-steps} lists the exact $39$-step join/meet construction of the $23$-point, $22$-line, $81$-edge bipartite girth-$6$ witness $B_{\mathrm{nilp}}$ (archived in \texttt{data/b\_nilp\_so3\_witness.json}) from the six canonical base points
\[
O=(0,0,1),\quad U=(1,1,1),\quad H=(1,0,0),\quad V=(0,1,0),\quad S=(s,0,1),\quad C_0=(c,0,1)
\]
over $\Z[c,s]$. Each step $k \in \{1, \dots, 39\}$ defines a unique non-base vertex as $\mathrm{in}_1 \times \mathrm{in}_2 = \mathrm{scale}_k \cdot \mathrm{out}_k$ in $\Z[c,s]^3$ and consumes $2$ incidences; together with the $2$ base-line incidences $(S, l_x)$ and $(C_0, l_x)$, this accounts for $2 + 2(39) = 80$ identically zero incidences over $\Z[c,s]$. The sole nonconstant scale is $c - 1$ at Step~39, and the $81$st incidence $(Z, L_{\mathrm{tan}})$ evaluates to $-(s - c - 1)^2$ over $\Z[c,s]$, certifying $\mathcal{O}_{\mathcal{I}_0} \cong \Z[c, (c-1)^{-1}][\varepsilon]/(\varepsilon^2)$ with $\varepsilon = s - c - 1$. (The comparison point $(c, s) = (1, 3)$ over $\F_{1009}$ with tangent dimension $9$ lies outside the localized chart $c - 1 \in R^\times$ on an alternative chart where $Q_1 = Q_2$.)

\begin{table}[h]
\centering
\scriptsize
\begin{tabular}{rlll|rlll}
\hline
\# & Op & Inputs $\to$ Output & Scale & \# & Op & Inputs $\to$ Output & Scale \\
\hline
1 & join & $(O, H) \to l_x$ & $1$ & 21 & join & $(Y_c, H) \to l_{Y_c H}$ & $1$ \\
2 & join & $(O, V) \to l_y$ & $-1$ & 22 & meet & $(l_{Y_c H}, l_{x1}) \to W_c$ & $-1$ \\
3 & join & $(H, V) \to l_\infty$ & $1$ & 23 & join & $(O, W_c) \to l_{OW_c}$ & $-1$ \\
4 & join & $(U, V) \to l_{x1}$ & $-1$ & 24 & join & $(C_0, V) \to l_{C_0 V}$ & $-1$ \\
5 & join & $(U, H) \to l_{y1}$ & $1$ & 25 & meet & $(l_{OW_c}, l_{C_0 V}) \to Z_c$ & $1$ \\
6 & meet & $(l_{x1}, l_x) \to E_x$ & $1$ & 26 & join & $(Z_c, H) \to l_{Z_c H}$ & $1$ \\
7 & meet & $(l_{y1}, l_y) \to E_y$ & $-1$ & 27 & meet & $(l_{Z_c H}, l_y) \to Y_{c2}$ & $-1$ \\
8 & join & $(E_x, E_y) \to l_{\mathrm{diag},-1}$ & $-1$ & 28 & join & $(Y_{c2}, D_m) \to l_{Y_{c2} D_m}$ & $1$ \\
9 & meet & $(l_{\mathrm{diag},-1}, l_\infty) \to D_m$ & $1$ & 29 & meet & $(l_{Y_{c2} D_m}, l_{x1}) \to W_{cm1}$ & $-1$ \\
10 & join & $(O, U) \to l_{\mathrm{diag},+1}$ & $-1$ & 30 & join & $(W_{cm1}, H) \to l_{W_{cm1} H}$ & $1$ \\
11 & meet & $(l_{\mathrm{diag},+1}, l_\infty) \to D_p$ & $-1$ & 31 & meet & $(l_{W_{cm1} H}, l_{C_0 V}) \to Q_1$ & $-1$ \\
12 & join & $(S, D_m) \to l_{S D_m}$ & $1$ & 32 & meet & $(l_{W_{cm1} H}, l_y) \to Y_{cm1}$ & $-1$ \\
13 & meet & $(l_{S D_m}, l_y) \to Y_s$ & $-1$ & 33 & join & $(Y_{cm1}, D_m) \to l_{Y_{cm1} D_m}$ & $1$ \\
14 & join & $(Y_s, H) \to l_{Y_s H}$ & $1$ & 34 & meet & $(l_{Y_{cm1} D_m}, l_x) \to X_{cm1}$ & $1$ \\
15 & meet & $(l_{Y_s H}, l_{x1}) \to W_s$ & $-1$ & 35 & join & $(X_{cm1}, D_p) \to l_{X_{cm1} D_p}$ & $-1$ \\
16 & join & $(O, W_s) \to l_{OW_s}$ & $-1$ & 36 & meet & $(l_{X_{cm1} D_p}, l_y) \to Y_{1mc}$ & $1$ \\
17 & join & $(S, V) \to l_{SV}$ & $-1$ & 37 & join & $(Y_{1mc}, H) \to l_{Y_{1mc} H}$ & $1$ \\
18 & meet & $(l_{OW_s}, l_{SV}) \to Z$ & $1$ & 38 & meet & $(l_{Y_{1mc} H}, l_{x1}) \to Q_2$ & $-1$ \\
19 & join & $(C_0, D_m) \to l_{C_0 D_m}$ & $1$ & 39 & join & $(Q_1, Q_2) \to L_{\mathrm{tan}}$ & $c - 1$ \\
20 & meet & $(l_{C_0 D_m}, l_y) \to Y_c$ & $-1$ & & & & \\
\hline
\end{tabular}
\caption{Exact $39$-step triangular join/meet construction of $B_{\mathrm{nilp}}$ over $\Z[c, s]$.}
\label{tab:bnilp-steps}
\end{table}

\end{document}